\documentclass[11pt,letterpaper]{amsart}

\usepackage[hcentering,textwidth=6.15in,textheight=9.13in,headheight=14pt]{geometry}
\usepackage{amssymb, mathtools}
\usepackage{microtype, fancyvrb, xcolor}
\definecolor{link}{HTML}{165570}
\usepackage[colorlinks,allcolors=link,pdftitle={Rigid curves in projective space},pdfauthor={Dawei Chen}]{hyperref}
\usepackage{cleveref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\PP}{\mathbf P}
\newcommand{\C}{\mathbf C}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\M}{\mathcal M}
\newcommand{\Hil}{\mathcal H}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}

\begin{document}

\title{Rigid curves in projective space}

\author{Dawei Chen}

\address{Department of Mathematics, Boston College, Chestnut Hill, MA 02467, USA}
\email{dawei.chen@bc.edu}

\date{December 14, 2026}

\subjclass[2020]{Primary 14C05; Secondary 14G35, 14H10, 14H51}

\keywords{Rigid curves, Hilbert schemes, modular curves, Brill--Noether loci, Petri and Gaussian maps}

\begin{abstract}
We study the theta embeddings of the modular curves $X(29)$, $X(31)$ and $X(37)$ in $\PP^{13}$, $\PP^{14}$ and $\PP^{17}$, respectively.  In each case we show that every first-order embedded deformation is induced by a projective transformation. This answers a question of Harris and Morrison on the existence of rigid curves of positive genus.  The curves together with their hyperplane bundles give reduced isolated points of universal Brill--Noether loci of pairs, answering a question of Pflueger.
\end{abstract}

\maketitle

\section{Introduction}

Let $\Hil_{d,g,r}$ be the open subscheme of the Hilbert scheme parametrizing smooth irreducible nondegenerate curves of degree $d$ and genus $g$ in $\PP^r$ over $\C$. When $\Hil_{d,g,r}$ is nonempty, let $l_{d,g,r}$ be the \emph{least dimension} of its irreducible components. Harris and Morrison \cite[\S1.E, p.~29, Question~2]{HM} ask how small this dimension can be.

For $[C] \in \Hil_{d,g,r}$, let $N$ be the normal bundle of $C$. The standard deformation estimate gives
\[
 l_{d,g,r} \ge \chi(N) = (r + 1)d - (r - 3)(g - 1).
\]
Oh and Rao \cite{OR} proved the lower bound $4d$ for every component of the full Hilbert scheme of curves in $\PP^3$. For space curves of high genus one can do better \cite[Theorem~1.3]{C}. For $r \ge 4$ the Hilbert number $\chi(N)$ can be negative. Projective transformations give a second lower bound when $g \ge 2$.
\begin{align}
\label{eq:dimension}
 l_{d,g,r} \ge \dim \PGL_{r+1} = (r + 1)^2 - 1.
\end{align}
The connected group $\PGL_{r+1}$ preserves each component.  Since $C$ is nondegenerate, the stabilizer of $[C]$ acts faithfully on $C$ and hence is finite for $g \ge 2$. Thus every orbit has dimension $(r + 1)^2 - 1$. Equality holds in \eqref{eq:dimension} precisely when some component is a single $\PGL_{r+1}$-orbit, since every orbit in a component of this dimension is open in it.

Following Eisenbud and Harris \cite[\S19.8, pp.~345--346]{EH}, we call a curve in such a component \emph{rigid}. We call it \emph{deformation-rigid} if every first-order embedded deformation is induced by a projective transformation.  A weaker condition is that the component map to a point of $\M_g$. We then call the component \emph{rigid in moduli} and the curve \emph{moduli-rigid}. The linear series may still vary on the fixed curve, so the dimension of the component may exceed $(r + 1)^2 - 1$.

Harris and Morrison \cite[\S1.E]{HM} record the conjecture that the only rigid curves are rational normal curves.  Keem, Kim and Lopez \cite[\S1, Corollary~3.6 and Theorem~4.1]{KKL} discuss the stronger conjecture that no component is rigid in moduli in positive genus. They prove it in $\PP^3$ and in several ranges in higher dimensions. For a component with fewer moduli than expected, see \cite[Example~3.1(ii)]{K}.

In $\PP^4$ the author ruled out rigidity for $g > 3d^{3/2} + O(d)$ and proposed an asymptotic analogue in higher dimensions \cite[Theorem~1.5 and Conjecture~1.6]{C}. Our examples leave that asymptotic question open.

The following curves of positive genus are rigid in all three senses.

\begin{theorem}
\label{main}
For $p = 29, 31, 37$, let $C = X(p)$ and $r = (p - 3)/2$. The theta embedding $C \hookrightarrow \PP^r$ is given by a complete linear series $|L|$ and is deformation-rigid. The full Hilbert scheme is smooth of dimension $(r + 1)^2 - 1$ at $[C]$, and the component of $\Hil_{d,g,r}$ containing $[C]$ is a single $\PGL_{r+1}$-orbit. In particular, this component is rigid in moduli and $l_{d,g,r} = (r + 1)^2 - 1$. The numerical invariants are as follows.
\[
\renewcommand{\arraystretch}{1.12}
\setlength{\arraycolsep}{10pt}
\begin{array}{c|rrr|r}
 p & g & d & r & l_{d,g,r} \\ \hline
 29 &  806 & 455 & 13 & 195 \\
 31 & 1001 & 560 & 14 & 224 \\
 37 & 1768 & 969 & 17 & 323
\end{array}
\]
\end{theorem}

The Hilbert numbers are $-1680$, $-2600$ and $-7296$, respectively. In each case the bound~\eqref{eq:dimension} is attained. These examples suggest that the theta embedding of $X(p)$ in $\PP^{(p - 3)/2}$ may be deformation-rigid for all sufficiently large primes $p$. This would give examples of arbitrarily large genus in increasing dimension.

For each embedding in \Cref{main}, forgetting the projective coordinates leaves a pair $(C, L)$. By \Cref{pairs} this pair is a reduced isolated point of the universal Brill--Noether locus $\mathcal W^r_{d,g}$ parametrizing degree-$d$ line bundles with at least $r + 1$ sections on varying smooth curves of genus $g$. Pflueger \cite[Conjecture~2.1]{P} records the conjecture that every component of $\mathcal W^r_{d,g}$ has dimension at least $c(r)g$ for some $c(r) > 0$ depending only on $r$. Our examples rule out such a bound for $r = 13, 14, 17$.

\subsection*{Idea of the proof}

For a smooth curve $C$ of genus at least two embedded by a complete linear series $|L|$, deformation-rigidity is equivalent to the surjectivity of both the Petri and Gaussian maps (\Cref{rigidity}). The Petri map controls variations of the embedding on the fixed curve, while the Gaussian map detects which first-order deformations of the abstract curve lift to embedded deformations.

The Petri map multiplies sections of $L$ and $K_C - L$. The Gaussian map sends relations among these products to quadratic differentials. To test both maps at once, we pair the values and first derivatives of sections of $L$ with sections of $K_C - L$. The resulting map $\Psi$ has rank equal to the sum of the two ranks.

Write $p = 2k + 1$, so that $r = k - 1$. A level structure on an elliptic curve $E$ allows us to embed $E$ by $|pO|$ in a fixed $\PP^{p-1}$. As the marked curve varies, its origin $O$ traces out a curve in a linear subspace $\PP^{k-1}$. Its closure is $X(p)$. A coordinate hyperplane cuts out a divisor $D$ supported at just $k - 1$ cusps (\Cref{theta}).

Put $C = X(p)$ and $L = \mathcal O_C(D)$. The theta series give the expansions of the coordinate sections at the cusps in $D$. To compute $\Psi$ we also need expansions of a basis of $H^0(K_C - L)$. We recover these from the restriction map
\[
 H^0(9L) \longrightarrow H^0(9L|_{8D}).
\]
Its kernel is $s_1^8H^0(L)$, where $s_1$ cuts out $D$, and its cokernel is dual to $H^0(K_C - L)$. Since $h^0(L) \ge k$, Riemann--Roch bounds the rank of restriction from above. In our three examples the restricted products of nine coordinate sections attain this bound. Thus the coordinates span $H^0(L)$, and the linear forms annihilating the restricted products give, by residues, the truncated expansions of the residual series. We use degree nine because, for every prime $p \ge 7$, the expansions along $8D$ determine a quadratic differential even after we lose one coefficient at each cusp by differentiation.

The rank criterion in \Cref{residual} applies to any $m$ with $md > 2g - 2$. The matrix $B$ records the restricted products and $J$ the truncated images under $\Psi$. We compute their ranks for $p = 29, 31, 37$ in \Cref{examples}. Appendix~\ref{code} explains how the translation $\tau \mapsto \tau + 1$ simplifies the computation.

\newpage

\subsection*{Acknowledgements}

When the author was a graduate student, the first research problem his adviser Joe Harris suggested to him was to bound the dimensions of Hilbert schemes of curves. It led to the paper \cite{C}, and the question has been dear to him ever since. The author eventually found the rigid curves in this paper with the assistance of ChatGPT.

During the preparation of this work, the author was funded in part by Simons Travel Support for Mathematicians. The author also thanks Izzet Coskun, Ethan Cotterill, Maksym Fedorchuk, Changho Keem, and Scott Nollet for discussions about Hilbert schemes and for their encouragement early in his career.

\section{The deformation criterion}
\label{tangent}

Let $C$ be a smooth curve of genus $g \ge 2$ and $L$ a line bundle on $C$. Write $M = K_C - L$ for the residual line bundle. The bundle $P^1(L)$ of first principal parts has fiber $H^0(L|_{2x})$ at $x$. A section $s$ of $L$ gives a section $j^1(s)$ of $P^1(L)$ by restriction to $2x$ as $x$ varies. In a local frame in which $s$ has coefficient $f$, we have $j^1(s) = (f, df)$.

Tensoring the defining sequence of $P^1(L)$ by $M$ gives
\begin{equation}
\label{principal}
 0 \longrightarrow 2K_C \longrightarrow P^1(L) \otimes M
 \longrightarrow K_C \longrightarrow 0 .
\end{equation}
Consider the map
\begin{equation}
\label{psi}
 \Psi\colon H^0(L) \otimes H^0(M) \longrightarrow
 H^0(P^1(L) \otimes M), \qquad
 s \otimes \eta \longmapsto j^1(s) \otimes \eta .
\end{equation}
Projecting $\Psi$ to $H^0(K_C)$ gives the Petri map $\mu$. On $\ker \mu$, the map $\Psi$ takes values in $H^0(2K_C)$ and coincides with the first Gaussian map $\gamma$ for the pair $(L, K_C - L)$ (see \cite[\S2, p.~2029]{Fa}). Explicitly,
\[
 \begin{aligned}
 \mu\colon H^0(L) \otimes H^0(M) & \longrightarrow H^0(K_C),
 & s \otimes \eta & \longmapsto s \eta, \\
 \gamma\colon \ker \mu & \longrightarrow H^0(2K_C),
 & \sum_i s_i \otimes \eta_i & \longmapsto \sum_i \eta_i\,ds_i .
 \end{aligned}
\]
Here $ds_i$ is computed in a local frame of $L$. The terms arising from a change of frame cancel since $\sum_i s_i \eta_i = 0$.

\begin{proposition}[Rigidity criterion]
\label{rigidity}
Let $C \subset \PP^r$ be a smooth curve of genus $g \ge 2$ embedded by a complete linear series $|L|$ of degree $d$. Then
\[
 \begin{aligned}
 h^0(N_{C/\PP^r})
 & = (r + 1)^2 - 1 + \dim \coker \Psi \\
 & = (r + 1)^2 - 1 + \dim \coker \mu
                   + \dim \coker \gamma .
 \end{aligned}
\]
In particular, the following conditions are equivalent.
\begin{enumerate}
 \item[\textup{(i)}] $C$ is deformation-rigid.
 \item[\textup{(ii)}] The map $\Psi$ is surjective.
 \item[\textup{(iii)}] The Petri map $\mu$ and the Gaussian map $\gamma$ for the pair $(L, K_C - L)$ are both surjective.
\end{enumerate}
If these conditions hold, the full Hilbert scheme is smooth at $[C]$, and the component of $\Hil_{d,g,r}$ containing $[C]$ is a single $\PGL_{r+1}$-orbit.
\end{proposition}

\begin{proof}
Write $N = N_{C/\PP^r}$. Since $L$ is very ample, the restriction map $H^0(L) \to H^0(L|_{2x})$ is surjective. Its kernel consists of the linear forms vanishing on the tangent line to $C$ at $x$. As $x$ varies, we obtain the standard exact sequence \cite[\S5, (21)--(23)]{AFRW}
\begin{equation}
\label{jets}
 0 \longrightarrow N^\vee \otimes L
 \longrightarrow H^0(L) \otimes \mathcal O_C
 \longrightarrow P^1(L) \longrightarrow 0 .
\end{equation}
Tensoring \eqref{jets} by $M$ and taking global sections gives $\ker \Psi = H^0(N^\vee \otimes K_C) = H^1(N)^\vee$ by Serre duality. Using $h^0(M) = g - d + r$ and $\chi(N) = (r + 1)d - (r - 3)(g - 1)$, we obtain
\begin{equation}
\label{rank}
 \begin{aligned}
 h^0(N) & = \chi(N) + (r + 1)h^0(M) - \rank \Psi \\
       & = (r + 1)^2 - 1 + 4g - 3 - \rank \Psi .
 \end{aligned}
\end{equation}
Since $H^1(2K_C) = 0$, \eqref{principal} gives $h^0(P^1(L) \otimes M) = h^0(K_C) + h^0(2K_C) = 4g - 3$. Substituting in \eqref{rank} gives the formula for $h^0(N)$ in terms of $\coker \Psi$. For the second formula, projection onto $H^0(K_C)$ maps $\im \Psi$ onto $\im \mu$ with kernel $\im \gamma$, so $\rank \Psi = \rank \mu + \rank \gamma$.

The Hilbert tangent space $H^0(N)$ contains the tangent space to the $\PGL_{r+1}$-orbit, which has dimension $(r + 1)^2 - 1$. Thus $C$ is deformation-rigid precisely when $h^0(N) = (r + 1)^2 - 1$, proving the equivalences. In this case the local dimension of the Hilbert scheme equals its tangent space dimension, so it is smooth at $[C]$. As in the introduction, every orbit in the component is then open, so irreducibility gives the last assertion.
\end{proof}

The two surjectivity conditions in \textup{(iii)} have a simple geometric interpretation. The connecting map $H^0(N_{C/\PP^r}) \to H^1(T_C)$ in the normal sequence forgets the embedding. Its kernel consists of first-order variations of the embedding on the fixed curve. By the Euler sequence, the quotient of this kernel by the tangent space to the $\PGL_{r+1}$-orbit is $(\coker \mu)^\vee$ \cite[Lemma~4.1, pp.~526--527]{L}. Thus $\mu$ is surjective precisely when all such variations come from projective transformations.

The image of the connecting map consists of the first-order deformations of the abstract curve that lift to embedded deformations. Under Serre duality it is the annihilator of $\im \gamma$ \cite[\S2, following (2.2)]{F}. Thus $\gamma$ is surjective precisely when every embedded first-order deformation leaves the abstract curve fixed.

\section{The modular curve in projective space}
\label{theta}

Let $p = 2k + 1 \ge 7$ be prime. A point of $Y(p)$ represents an elliptic curve $E$ with an ordered basis $(P, Q)$ of $E[p]$ having prescribed Weil pairing. Write $C = X(p)$ for the smooth compactification of $Y(p)$.

The marking allows us to embed all the elliptic curves in the same $\PP^{p-1}$. As $(E, P, Q)$ varies, the image of the origin $O$ traces out a curve in a linear subspace $\PP^{k-1}$. Its closure is the image of $C$ under the classical theta embedding.

We use the convention
\[
 E = E_\tau = \C/(\Z + \Z\tau), \qquad P = 1/p, \qquad Q = \tau/p,
\]
where $\tau$ lies in the upper half-plane.  The natural map $C \to X(1)$ has degree $p(p^2 - 1)/2$ and ramification indices $2, 3, p$ over the two elliptic points and the cusp, respectively \cite[Theorem~2.22 and Example~2.23]{Mi}. Thus $C$ has $(p^2 - 1)/2$ cusps, each of width $p$, and by Riemann--Hurwitz its genus is
\[
 g = 1 + \frac{(p^2 - 1)(p - 6)}{24}
   = 1 + \frac{k(k + 1)(2k - 5)}6 .
\]

\subsection*{Coordinates on an elliptic curve}

Fix $(E, P, Q) \in Y(p)$. Embed $E$ by $|pO|$ and consider the isogeny $\pi_P\colon E \to E/\langle P\rangle$. Each of the $p$ fibers of $\pi_P$ meeting $E[p]$ is a hyperplane section, since the points of each coset $\langle P\rangle - aQ$ sum to $O$. For $a$ modulo $p$, choose $x_a \in H^0(E, \mathcal O_E(pO))$ with
\[
 (x_a)_0 = \pi_P^*[\pi_P(-aQ)] = \sum_{v \in \F_p} [vP - aQ].
\]
The pullback by translation by $P$ preserves each line $\C x_a$, while the pullback by translation by $Q$ permutes these lines cyclically. By the Weil pairing, the commutator of lifts of these two actions is a primitive $p$th root of unity. Thus the $x_a$ have distinct eigenvalues for the lift of translation by $P$ and form a basis.

Put $\zeta = \exp(2\pi \mathrm{i}/p)$. We normalize the coordinates $x = (x_a)$, uniquely up to a common factor, so that translations and inversion act on $E \subset \PP^{p-1}$ as follows.
\[
\begin{aligned}
 S & \longmapsto S + P & \qquad & \longleftrightarrow \qquad A_P, & (A_P x)_a & = \zeta^a x_a, \\
 S & \longmapsto S + Q & & \longleftrightarrow \qquad A_Q, & (A_Q x)_a & = x_{a+1}, \\
 S & \longmapsto -S & & \longleftrightarrow \qquad A_{-1}, & (A_{-1} x)_a & = x_{-a}.
\end{aligned}
\]
With our indexing of the cosets, $A_Q$ is the inverse of Fisher's $M_2$ \cite[Lemma~2.1, pp.~539--540]{Fi}. The theta functions below give this normalization.  Up to a common factor, any rescaling preserving $A_Q$ has the form $x_a \mapsto \lambda^a x_a$ with $\lambda^p = 1$. Inversion forces $\lambda^2 = 1$, hence $\lambda = 1$.

Only $x_0$ vanishes at $O$, and its zero is simple. For $a \ne 0$, inversion interchanges $x_a/x_0$ and $x_{-a}/x_0$ and acts by $-1$ on the tangent space at $O$. Thus the two functions have opposite principal parts, so $x_{-a}(O) = -x_a(O)$. The image of $O$ is
\[
 [0 : x_1(O) : \cdots : x_k(O) : -x_k(O) : \cdots : -x_1(O)] \in \PP^{p-1}.
\]
Thus $x_1, \ldots, x_k$ give coordinates on the projectivized $(-1)$-eigenspace of $A_{-1}$.

\subsection*{The image of the zero section}

Now let $(E, P, Q)$ vary over $Y(p)$. Evaluating the coordinates along the zero section of the family gives a map
\[
\begin{aligned}
 \phi\colon Y(p) & \longrightarrow \PP^{k-1}, \\
 (E, P, Q) & \longmapsto [x_1(O) : \cdots : x_k(O)].
\end{aligned}
\]
V\'elu \cite[\S10.2, (10.1)--(10.2), and Th\'eor\`eme~10.6, p.~145]{Ve} showed that $\phi$ extends to a closed embedding of $C$. For injectivity on $Y(p)$, Fisher \cite[\S2.1, p.~540]{Fi} observes that $x(O)$ determines the $p^2$ points $A_P^i A_Q^j x(O)$ of $E[p]$. Every quadric through them contains $E$ since $p^2 > 2p$. As an elliptic normal curve of degree $p$ is cut out by quadrics, we recover $E$ together with $P = A_P x(O)$ and $Q = A_Q x(O)$.

The linear forms on $\PP^{k-1}$ cut out a base-point-free series $(L, V)$ on $C$, where $L = \phi^* \mathcal O_{\PP^{k-1}}(1)$ and $V \subseteq H^0(L)$. By \cite[Theorem~2.6(1), p.~72]{D},
\[
 d = \deg L = \frac{(p - 3)(p^2 - 1)}{48} = \binom{k + 1}{3}.
\]

For $1 \le a \le k$, the hyperplane $x_a = 0$ in $\PP^{p-1}$ cuts out the $p$ points of $\langle P\rangle - aQ$ on $E$. Since this coset never contains $O$, the corresponding hyperplane in $\PP^{k-1}$ meets $C$ only at the cusps.

Each cusp is a smooth point of $C$. The fiber of the universal family over it is a cycle of $p$ rational curves \cite[Introduction, (ii)(b), p.~6]{Ve}. The intersection multiplicity of $C$ with a coordinate hyperplane at a cusp is the vanishing order of the corresponding section of $L$ there. We compute it by following the image of the origin over a punctured neighborhood of the cusp.

To locate these intersections, consider the map
\[
 X(p) \longrightarrow X_0(p), \qquad
 (E, P, Q) \longmapsto (E, \langle P\rangle).
\]
We shall see that the cusps above $\infty \in X_0(p)$ account for the full degree $d$ of each coordinate hyperplane section.

The cusp of $X(p)$ represented by $\sigma(\infty)$ is determined by the first column of $\sigma \in \mathrm{SL}_2(\Z)$ modulo $p$, up to sign. The cusps above $\infty \in X_0(p)$ are those with $\sigma \in \Gamma_0(p)$. We label them
\[
 c_u\ \longleftrightarrow\ \pm \begin{pmatrix} u \\ 0 \end{pmatrix},
 \qquad u \in I \coloneqq \{1, 3, \ldots, p - 2\},
\]
where $I$ represents $\F_p^\times/\{\pm 1\}$. In particular, $c_1$ is the cusp of $X(p)$ represented by $\infty \in \PP^1(\mathbf Q)$.

Changes of marking preserving $\langle P\rangle$ act transitively on the $c_u$. They permute the fibers of $\pi_P$ meeting $E[p]$, hence also the coordinate hyperplanes. Thus the expansions at one of these cusps determine those at all the others.

\subsection*{Expansions at \texorpdfstring{$c_1$}{c1}}

We first fix $\tau$ and let $w$ vary on the universal cover of $E_\tau$. Since $P = 1/p$, the isogeny $\pi_P\colon E_\tau \to E_{p\tau}$ is induced by $w \mapsto pw$. The odd theta function on $E_{p\tau}$ vanishes simply at the origin and nowhere else modulo the lattice. Its pullback cuts out $\langle P\rangle$, the divisor of $x_0$. Translation by $aQ$ pulls this divisor back to that of $x_a$. In Mumford's notation \cite[Chapter~I, \S3, p.~10]{Mu}, with $q^\nu = \exp(2\pi \mathrm{i} \nu \tau)$, we take
\[
 \begin{aligned}
 x_0(w) & = -\mathrm{i}\,\vartheta_{1/2,\,1/2}(pw, p\tau), \\
 x_a(w) & = (-1)^a q^{a^2/(2p)}\exp(2\pi \mathrm{i} aw)\,x_0(w + a\tau/p).
 \end{aligned}
\]
The exponential restores the multipliers of $x_0$, and the scalar normalizes the cyclic action of $Q$. Indeed, the transformation laws of the odd theta function give $x_{a+p} = x_a$ and
\[
 \begin{aligned}
 x_a(w + 1/p) & = -\zeta^a x_a(w), \\
 x_a(w + \tau/p) & = -q^{-1/(2p)}\exp(-2\pi \mathrm{i} w)x_{a+1}(w), \\
 x_a(-w) & = -x_{-a}(w).
 \end{aligned}
\]
These are the projective actions of $A_P$, $A_Q$ and $A_{-1}$.

We now set $w = 0$ and let $\tau$ vary along the zero section.  Completing the square in the exponent of $q$ gives the coordinates of $\phi$
\[
 z_j \coloneqq (-1)^a x_a(O) = \sum_{n \in \Z} (-1)^n q^{(j + 2pn)^2/(8p)},
 \qquad j = p + 2a, \quad a \in \Z .
\]
The subscript of $x_a$ is taken modulo $p$, but the sign uses the integer $a = (j - p)/2$. Thus $z_{j+2p} = -z_j$. For $j \in I = \{1, 3, \ldots, p - 2\}$ the $z_j$ are the original $k$ coordinates up to signs and permutation. Viewing $z_j$ as a linear form on $\PP^{k-1}$, we write $s_j = \phi^* z_j \in V \subseteq H^0(L)$.

Since $c_1$ has width $p$, $t_1 = q^{1/p}$ is a local parameter on $C$ at $c_1$. Dividing out the common factor $t_1^{1/8}$ leaves the projective point unchanged and gives power series with distinct leading terms $t_1^{(j^2 - 1)/8}$. Since the first series is a unit, these series represent the $s_j$ in a common local trivialization of $L$ at $c_1$. For instance, $z_3/z_1 = t_1 + \cdots$, so $z_3 = 0$ meets $C$ transversely at $c_1$. In general the $s_j$ form a basis of $V$ adapted to the vanishing sequence at $c_1$,
\[
 \operatorname{ord}_{c_1}(s_{2i+1}) = \binom{i + 1}{2},
 \qquad 0 \le i < k .
\]

\subsection*{A hyperplane section}

Farkas, Kopeliovich and Kra \cite[\S4.1, Lemmas~5.1--5.2 and Proposition~6.1]{FKK} computed the divisor of $s_1$, denoted by $D_0$ in their notation. Their modified theta constant $\varphi_i$ agrees with $z_{2i+1}$ up to a nonzero scalar. We use the change of marking to obtain the simultaneous expansions of all the $s_j$ needed in \Cref{residual}.

\begin{lemma}
\label{divisor}
The hyperplane $z_1 = 0$ cuts out on $C$ the divisor
\[
 D \coloneqq (s_1)_0 = \sum_{u \in I} \delta_u c_u, \qquad
 \delta_u \coloneqq \frac{u^2 - 1}{8}.
\]
Its support consists of the $k - 1$ cusps $c_3, c_5, \ldots, c_{p-2}$. For each $u \in I$ one can choose a local parameter $t_u$ at $c_u$ and a local trivialization of $L$ such that
\begin{equation}
\label{expansion}
 s_j(t_u) = \sum_{n \in \Z} (-1)^n t_u^{((uj + 2pn)^2 - 1)/8},
 \qquad j \in I .
\end{equation}
\end{lemma}

\begin{proof}
Choose $\sigma \in \mathrm{SL}_2(\Z)$ with
\[
 \sigma \equiv \begin{pmatrix} u & 0 \\ 0 & u^{-1} \end{pmatrix} \pmod p .
\]
As $\operatorname{Im} \tau \to \infty$, the point represented by $\sigma\tau$ approaches $c_u$ on $C$. Multiplication by $\sigma_{21}\tau + \sigma_{22}$ identifies $E_{\sigma\tau}$ with $E_\tau$ and carries the standard marking to $(u^{-1}P, uQ)$.

In the coordinates $(x_{ua})_a$, translation by $u^{-1}P$, translation by $uQ$ and inversion act projectively by $A_P$, $A_Q$ and $A_{-1}$, respectively. By uniqueness, $(x_{ua})_a$ give the coordinates for the new marking. For $j = p + 2a$, we have $p + 2ua = uj + (1 - u)p$. Since $u$ is odd and $z_{j+2p} = -z_j$, we obtain
\[
 (-1)^a x_{ua}(O) = (-1)^{(1 - u)/2}z_{uj}.
\]
Choose the parameter $t_u$ at $c_u$ so that $t_u(\sigma\tau) = t_1(\tau)$. Removing the common sign and the factor $t_u^{1/8}$ gives \eqref{expansion}. For the unique $j \in I$ with $uj \equiv \pm 1 \pmod{2p}$, the series in \eqref{expansion} is a unit.  Thus the series represent all the $s_j$ in a common local trivialization of $L$ at $c_u$.

For $j = 1$ the leading term is $t_u^{\delta_u}$, since $1 \le u < p$. This accounts for the whole divisor, as $\sum_{u \in I} \delta_u = \binom{k + 1}{3} = d$.
\end{proof}

For $j \in I$, the change of marking $(P, Q) \mapsto (j^{-1}P, jQ)$ pulls $D$ back to $(s_j)_0$, permuting the multiplicities among the $c_u$. With $z_1 = 0$ the multiplicity at $c_u$ is simply $\delta_u$.

\section{A rank criterion for rigidity}
\label{residual}

By \Cref{rigidity} we need to show that the $k$ coordinate sections $s_j$ span $H^0(L)$ and that the map $\Psi$ in \eqref{psi} is surjective. The equality $V = H^0(L)$ means that $C = X(p)$ is \emph{linearly normal}, that is, hyperplanes cut out the complete series $|L|$. This is part of a conjecture of Adler and Ramanan \cite[p.~106]{AR}, also recorded by Dolgachev \cite[p.~72, following Theorem~2.6]{D}.

Using \Cref{divisor} we form two matrices whose ranks we compute in \Cref{examples}. The restriction matrix $B$ allows us to verify linear normality and recover a basis of $H^0(M)$, where $M = K_C - L$. Since $\rank \Psi = \rank \mu + \rank \gamma$, both the Petri and Gaussian maps are surjective if the matrix $J$ of truncated images under $\Psi$ has rank $4g - 3$.

\subsection*{Restricting hypersurfaces}

Fix an integer $m \ge 2$ with $md > 2g - 2$. Since $D = (s_1)_0$, the sections of $mL$ vanishing along $(m - 1)D$ are the multiples of $s_1^{m-1}$. As $H^1(mL) = 0$, restriction and Serre duality give
\begin{equation}
\label{restriction}
 0 \longrightarrow H^0(L) \xrightarrow{\ \cdot s_1^{m-1}\ } H^0(mL)
 \xrightarrow{\ \alpha\ } H^0(mL|_{(m - 1)D})
 \longrightarrow H^0(M)^\vee \longrightarrow 0 .
\end{equation}
Since $s_1^{m-1}V \subseteq \ker \alpha$, we have $\rank \alpha \le h^0(mL) - k$, with equality precisely when $V = H^0(L)$. For a lower bound we use the composite
\begin{equation}
\label{composite}
 \operatorname{Sym}^m V \longrightarrow H^0(mL)
 \xrightarrow{\ \alpha\ } H^0(mL|_{(m - 1)D}).
\end{equation}
The first arrow restricts forms of degree $m$ to $C$. Its surjectivity means that hypersurfaces of degree $m$ cut out the complete series $|mL|$, a property called \emph{$m$-normality}. We can compute the image of \eqref{composite} without assuming $m$-normality.

Recall from \Cref{divisor} that $D = \sum_{u \in I} \delta_u c_u$, where $\delta_u = (u^2 - 1)/8$. For $u \in I \setminus \{1\}$ put $\ell_u = (m - 1)\delta_u$. By \eqref{expansion}, the restriction of $s_j$ to $(m - 1)D$ is
\[
 Z_j \coloneqq \bigl(s_j(t_u) \bmod t_u^{\ell_u}\bigr)_u \in
 R \coloneqq H^0(\mathcal O_{(m - 1)D}) = \bigoplus_{u \in I \setminus \{1\}}
 \C[t_u]/(t_u^{\ell_u}).
\]
Let $G_1, \ldots, G_n$ be the degree-$m$ monomials in the $s_j$, where $n = \binom{k + m - 1}{m}$. To form row $i$ of $B$, we restrict $G_i$ to $(m - 1)D$ by multiplying the corresponding $Z_j$ in $R$ and list the coefficients cusp by cusp. The matrix $B$ has $n$ rows and $\sum_u \ell_u = (m - 1)d$ columns and takes the form
\begin{equation}
\label{monomials}
 B = \bigl(\,B_3 \mid B_5 \mid \cdots \mid B_{p-2}\,\bigr),
 \qquad
 B_u =
 \begin{pmatrix}
  [t_u^0]G_1 & [t_u^1]G_1 & \cdots & [t_u^{\ell_u - 1}]G_1 \\
  {[t_u^0]G_2} & [t_u^1]G_2 & \cdots & [t_u^{\ell_u - 1}]G_2 \\
  \vdots & \vdots & & \vdots \\
  {[t_u^0]G_n} & [t_u^1]G_n & \cdots & [t_u^{\ell_u - 1}]G_n
 \end{pmatrix}.
\end{equation}
Here $[t_u^e]G_i$ denotes the coefficient of $t_u^e$ in the local expansion of $G_i$ at $c_u$.

Thus the row space of $B$ is the image of the composite map~\eqref{composite}. With $b \coloneqq g - 1 - d + k = \binom{k}{3}$, Riemann--Roch gives $h^0(M) = b + h^0(L) - k \ge b$, the bound of Farkas, Kopeliovich and Kra \cite[Proposition~6.1, p.~226]{FKK}. Hence by \eqref{restriction},
\begin{equation}
\label{bound}
 \rank B \le \rank \alpha
 = (m - 1)d - b - \bigl(h^0(L) - k\bigr) \le (m - 1)d - b .
\end{equation}
We have $\rank B = (m - 1)d - b$ precisely when $C$ is both linearly normal and $m$-normal. Indeed, equality on the right of \eqref{bound} gives $V = H^0(L)$. Equality on the left means that the restrictions of the $G_i$ span $\im \alpha$. Since the $G_i$ also include a basis of $\ker \alpha = s_1^{m-1}V$, they span $H^0(mL)$.

For $md \ge 2g + 1$, this also proves that $\phi$ is an embedding. Indeed, its $m$th Veronese is given by the very ample series $|mL|$ followed by a linear inclusion.

\subsection*{Recovering the residual series}

When $B$ attains the bound in \eqref{bound}, its row space is $\im \alpha$. By \eqref{restriction} the annihilator of this space is naturally isomorphic to $H^0(M)$. The following description by residues is a special case of Goppa duality \cite[Theorem~3.1 and Corollary~3.2, pp.~137--138]{EP}.

For $\xi \in H^0(mL)$ and $\eta \in H^0(M)$, dividing their product by $s_1^{m-1}$ gives a meromorphic differential with poles bounded by $(m - 1)D$. Near $c_u$ write
\[
 \xi = F_u(t_u), \qquad
 \frac{\eta}{s_1^{m-1}} = H_u(t_u)\frac{dt_u}{t_u^{\ell_u}}.
\]
Since $s_1(t_u)^{m-1}/t_u^{\ell_u}$ is a unit, we may use $H_u$ as the local coefficient of $\eta$ in a frame of $M$. The residue of $\xi\eta/s_1^{m-1}$ at $c_u$ is $[t_u^{\ell_u - 1}](F_u H_u)$. Summing over the cusps in $D$ gives a pairing on the truncated expansions $F, H \in R$,
\begin{equation}
\label{pairing}
 \langle F, H\rangle \coloneqq \sum_u [t_u^{\ell_u - 1}](F_u H_u).
\end{equation}
This pairing is perfect, with $t_u^i$ dual to $t_u^{\ell_u - 1 - i}$ at $c_u$.

By the residue theorem, $\langle \alpha(G_i), H\rangle = 0$ for every $i$. The map $\eta \mapsto H$ has kernel $H^0(M - (m - 1)D) = H^0(K_C - mD) = 0$. Since the annihilator of the row space of $B$ has dimension $(m - 1)d - \rank B = b = h^0(M)$, each of its elements comes from a unique residual section.

At $c_u$ the ordinary dot product pairs coefficients of equal degree, while the residue pairing~\eqref{pairing} pairs degrees $e$ and $\ell_u - 1 - e$. Thus the equations $\langle \alpha(G_i), H\rangle = 0$ read $Bv = 0$ for the column vector with entries $v_{u,e} \coloneqq [t_u^{\ell_u - 1 - e}]H_u$. Reversing the coefficients at each cusp in a basis of the right kernel of $B$ gives the truncated expansions $H^{(1)}, \ldots, H^{(b)} \in R$ of a basis of $H^0(M)$.

\subsection*{Values and first derivatives}
\label{joint}

In the local frames used for \eqref{pairing}, $\Psi(s_j \otimes \eta) = j^1(s_j) \otimes \eta$ is given at $c_u$ by
\[
 \bigl(s_j(t_u)H_u(t_u),\,s_j'(t_u)H_u(t_u)\bigr),
\]
where $s_j' = ds_j/dt_u$. The change of frame for $M$ rescales both entries by the same unit, since only $s_j$ is differentiated in \eqref{psi}.

As $Z_j$ determines $s_j'$ only modulo $t_u^{\ell_u - 1}$, we multiply the second entry by $t_u$ before truncating. The operator $t_u\,d/dt_u$ sends $t_u^n$ to $nt_u^n$ and so preserves $(t_u^{\ell_u})$. Applied at each cusp, it defines a derivation $\partial$ of $R$ with
\[
 \partial Z_j = \bigl(t_u s_j'(t_u) \bmod t_u^{\ell_u}\bigr)_u \in R.
\]

We multiply $Z_j$ and $\partial Z_j$ by each $H^{(i)}$ and list the coefficients as for $B$ to obtain
\begin{equation}
\label{rows}
 J = \begin{pmatrix}
  J_1 \\ J_3 \\ \vdots \\ J_{p-2}
 \end{pmatrix},
 \qquad
 J_j = \left(
 \begin{array}{c|c}
  Z_jH^{(1)} & (\partial Z_j)H^{(1)} \\
  Z_jH^{(2)} & (\partial Z_j)H^{(2)} \\
  \vdots & \vdots \\
  Z_jH^{(b)} & (\partial Z_j)H^{(b)}
 \end{array}
 \right).
\end{equation}
Thus $J$ has $kb$ rows and $2(m - 1)d$ columns. The left half records the truncated Petri products. On Petri relations the right half records the Gaussian images multiplied by $t_u$ at each $c_u$.

\goodbreak
\begin{proposition}[Rank criterion]
\label{criterion}
For any prime $p = 2k + 1 \ge 7$ the following are equivalent.
\begin{enumerate}
 \item[\textup{(i)}] The theta embedding of $X(p)$ is linearly normal and deformation-rigid.
 \item[\textup{(ii)}] For some integer $m \ge 2$ with $md > 2g - 2$, $B$ and the resulting matrix $J$ satisfy
 \[
  \rank B = (m - 1)d - \tbinom{k}{3}, \qquad
  \rank J = 4g - 3 .
 \]
 \item[\textup{(iii)}] Both equalities hold for all sufficiently large $m$.
\end{enumerate}
\end{proposition}

\begin{proof}
Assume \textup{(ii)}. By \eqref{bound}, $C$ is linearly normal. The rows of $J$ are the truncated images under $\Psi$ of a basis of $H^0(L) \otimes H^0(M)$. Thus $\rank \Psi \ge \rank J = 4g - 3$, so $\Psi$ is surjective and \Cref{rigidity} gives \textup{(i)}.

Conversely, assume \textup{(i)}. By Serre vanishing, $H^1(\PP^{k-1}, \mathcal I_C(m)) = 0$ for $m$ sufficiently large. Thus $C$ is $m$-normal and the first rank equality holds. Truncation is injective on $H^0(P^1(L) \otimes M)$ whenever
\begin{equation}
\label{truncation}
 \sum_{u \in I \setminus \{1\}} (\ell_u - 1) = (m - 1)d - (k - 1) > 4g - 4 .
\end{equation}
Indeed, suppose a section of $P^1(L) \otimes M$ has zero truncation. Its image in $K_C$ vanishes along $(m - 1)D$, hence identically. By \eqref{principal} the section is then a quadratic differential. Since the second entry in \eqref{rows} includes a factor of $t_u$, this differential vanishes to order at least $\ell_u - 1$ at each $c_u$ in $D$. These orders sum to more than $\deg (2K_C)$, so the differential is zero. Thus $\rank J = \rank \Psi = 4g - 3$ by \Cref{rigidity}. This gives \textup{(iii)}, hence \textup{(ii)}.
\end{proof}

Once $\rank B = (m - 1)d - b$, inequality~\eqref{truncation} ensures that $\rank J = \rank \Psi$, whether or not $\Psi$ is surjective. By \Cref{rigidity}, the space of first-order embedded deformations modulo projective transformations then has dimension $4g - 3 - \rank J$.

\subsection*{The plane quartic \texorpdfstring{$X(7)$}{X(7)}}

For $p = 7$ we can carry out the construction of $B$ and $J$ by hand. Here $g = 3$ and $D = c_3 + 3c_5$. For $m = 4$ we have $\ell_3 = 3$ and $\ell_5 = 9$, so the left side of \eqref{truncation} is $(\ell_3 - 1) + (\ell_5 - 1) = 10 > 4g - 4$. By \eqref{expansion},
\[
 Z_1 = (t_3, t_5^3), \qquad Z_3 = (0, -1), \qquad Z_5 = (-1, t_5).
\]
\begingroup
\setlength{\abovedisplayskip}{5pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{5pt plus 2pt minus 2pt}
Since the component of $Z_3$ at $c_3$ vanishes, we first consider the quartic monomials divisible by $Z_3$. They span $\{0\} \oplus \langle 1, t_5, \ldots, t_5^7\rangle$. Modulo this subspace the only nonzero products are
\[
 Z_5^4 \equiv (1, 0), \qquad Z_1Z_5^3 \equiv (-t_3, 0), \qquad
 Z_1^2Z_5^2 = (t_3^2, t_5^8).
\]
Thus $B$ has rank $11 = 3d - b$. Its row space consists of the pairs $F = (F_3, F_5) \in R$ with $[t_3^2]F_3 = [t_5^8]F_5$. Reversing each block of a generator $v$ of the right kernel of $B$ as in \eqref{pairing} gives
\[
 \begin{aligned}
 v & = (0, 0, 1 \mid 0, 0, 0, 0, 0, 0, 0, 0, -1)^{\mathsf T}, \\
 \operatorname{coeff}(H) & = (1, 0, 0 \mid -1, 0, 0, 0, 0, 0, 0, 0, 0)^{\mathsf T}.
 \end{aligned}
\]
Thus $H = (1, -1) \in R$. For instance, if row $i$ of $B$ corresponds to $F = Z_1^2Z_5^2 = (t_3^2, t_5^8)$, then
\[
 (Bv)_i = \langle F, H\rangle = [t_3^2]t_3^2 + [t_5^8](-t_5^8) = 1 - 1 = 0.
\]
Substituting $H$ into \eqref{rows} gives
\[
 J = \left(
 \begin{array}{c|c}
  (t_3, -t_5^3) & (t_3, -3t_5^3) \\
  (0, 1)          & (0, 0) \\
  (-1, -t_5)      & (0, -t_5)
 \end{array}
 \right).
\]
\endgroup
The three rows are already independent in the left half, as their components at $c_5$ are $-t_5^3$, $1$ and $-t_5$. Thus $\rank J = \rank \Psi = 3$. We can also see this directly from adjunction. Since $L = K_C$, the Petri map is an isomorphism and the Gaussian map has zero source.

The target of $\Psi$ has dimension $4g - 3 = 9$, leaving six independent first-order deformations modulo projective transformations. This agrees with the familiar count for plane quartics, $\dim |\mathcal O_{\PP^2}(4)| - \dim \PGL_3 = 14 - 8 = 6$.

\section{Examples of rigid curves}
\label{examples}

For $X(29)$, $X(31)$ and $X(37)$ we take $m = 9$ to ensure that truncation preserves the rank of $\Psi$. In fact, since $4g - 4 = 8d - 2k(k + 1)$, inequality~\eqref{truncation} holds for every prime $p \ge 7$ as soon as $m \ge 9$.

The matrix $B$ now records the degree-nine monomials restricted to $8D$. We first verify that $\rank B = 8d - b$, where $b = \binom{k}{3}$ and $k = (p - 1)/2$. By \eqref{bound} this establishes both linear normality and $9$-normality. We can then read off the rank of $\mu$ from the first $8d$ columns of $J$ and the rank of $\Psi$ from the whole matrix.

\begin{proof}[Proof of \Cref{main}]
The genera and degrees follow from \Cref{theta}. By \eqref{expansion}, $B$ has integer entries. We choose a rational basis of its right kernel and reverse the coefficients at each cusp as in \eqref{pairing}. Thus $J$ in \eqref{rows} has rational entries. For efficiency we split both matrices into smaller blocks using the action on $X(p)$ of the cyclic group generated by $\tau \mapsto \tau + 1$ (Appendix~\ref{code}). We compute all ranks by exact row reduction over $\mathbf Q$, obtaining
\[
\renewcommand{\arraystretch}{1.12}
\setlength{\arraycolsep}{7pt}
\begin{array}{c|rrr|rrr}
 p & 8d & b & \rank B & kb
   & \rank \mu & \rank J \\ \hline
 29 & 3640 & 364 & 3276 &  5096 &  806 & 3221 \\
 31 & 4480 & 455 & 4025 &  6825 & 1001 & 4001 \\
 37 & 7752 & 816 & 6936 & 14688 & 1768 & 7069
\end{array}
\]
In each case $\rank B = 8d - b$. The Petri rank is $g$, and adjoining the derivatives increases the rank by $3g - 3$, the dimension of $H^0(2K_C)$. Thus \Cref{criterion}\textup{(ii)} holds. The assertions about the Hilbert scheme follow from \Cref{rigidity} and the bound~\eqref{eq:dimension}.
\end{proof}

\subsection*{A consequence for Brill--Noether loci}
\label{bn}

Let $\mathcal W^r_{d,g}$ parametrize pairs $(C, L)$ consisting of a smooth curve of genus $g$ and a line bundle of degree $d$ with $h^0(L) \ge r + 1$. As in \cite[\S1.1, p.~194]{P23}, we work locally over a universal deformation of $C$, where the pullback of $\mathcal W^r_{d,g}$ has its usual determinantal structure in the relative Picard scheme.

\begin{corollary}
\label{pairs}
For each embedding in \Cref{main}, the pair $(X(p), L)$ is a reduced isolated point of $\mathcal W^r_{d,g}$.
\end{corollary}

\begin{proof}
Write $C = X(p)$ and consider a first-order deformation of $(C, L)$ in $\mathcal W^r_{d,g}$. We claim that all sections of $L$ lift.

Locally on the relative Picard scheme a two-term complex of vector bundles computes the cohomology of the varying line bundle. Since $h^0(L) = k = r + 1$ and $h^1(L) = b$, splitting off the largest possible identity block leaves a $b \times k$ matrix vanishing at $(C, L)$. Its entries generate the determinantal ideal of $\mathcal W^r_{d,g}$.

The matrix therefore vanishes along the deformation, so the sections form a free module of rank $k$ over the dual numbers. Lifting the basis defining $\phi$ gives an embedding since the map on the special fiber is a closed immersion. By deformation-rigidity a projective transformation reducing to the identity makes this embedding constant. Pulling back $\mathcal O_{\PP^r}(1)$ trivializes the deformation of $L$ as well.

Thus $T_{(C,L)}\mathcal W^r_{d,g} = 0$. By Nakayama's lemma the local ring of the determinantal locus is $\C$, and so is its ring of invariants under the finite group of automorphisms of $C$ preserving $L$.
\end{proof}

The relative Picard scheme has dimension $4g - 3$, so the $kb$ equations for $\mathcal W^r_{d,g}$ give the expected dimension
\[
 4g - 3 - kb = 3g - 3 + \rho = \chi(N_{C/\PP^r}) - \dim \PGL_{r+1},
 \qquad \rho \coloneqq g - (r + 1)(g - d + r).
\]
In our examples $\Psi$ maps a space of dimension $kb$ onto one of dimension $4g - 3$. The expected dimension is therefore $-\dim \ker \Psi$, namely $-1875$, $-2824$ and $-7619$, respectively.

These examples leave open whether a component of $\mathcal W^r_{d,g}$ can have both actual and expected dimension zero \cite[p.~199, before Question~1.9]{P23}.

By \Cref{pairs}, $L$ is also a reduced isolated point of $W^r_d(X(p))$. A different line bundle in this fiber, if one exists, might deform with the curve. We do not know in any of the three cases whether $[X(p)]$ is isolated in the Brill--Noether locus $\{[C] \in \M_g : W^r_d(C) \ne \varnothing\}$, the image of the forgetful map $\mathcal W^r_{d,g} \to \M_g$.

\appendix

\section{Verification of the ranks}
\label{code}

To reproduce the table in \Cref{examples}, copy the two code blocks in order from the \TeX{} source into \texttt{verify.py} and run \mbox{\texttt{python3 -IB verify.py}} with Python 3.10 or later. The program uses only the standard library and prints \texttt{PASS} after checking all three levels.

\subsection*{The weight decomposition}

The matrix $T = \left(\begin{smallmatrix} 1 & 1 \\ 0 & 1 \end{smallmatrix}\right)$ induces the automorphism $\tau \mapsto \tau + 1$ of order $p$ on $X(p)$. It fixes each $c_u$. At $c_1$ it sends $t_1 = \exp(2\pi \mathrm{i} \tau/p)$ to $\zeta t_1$, where $\zeta = \exp(2\pi \mathrm{i}/p)$. By \eqref{expansion}, $T^*(s_j/s_1) = \zeta^{\delta_j}s_j/s_1$, so we assign $s_j$ weight $\delta_j = (j^2 - 1)/8$ modulo $p$.

At $c_u$ in $D$ we truncate modulo $t_u^{\ell_u}$ with $\ell_u = 8\delta_u = u^2 - 1$. For the matrix $\sigma \equiv \operatorname{diag}(u, u^{-1}) \pmod p$ in the proof of \Cref{divisor}, $\sigma^{-1}T\sigma \equiv T^{u^{-2}} \pmod p$, so $T^*t_u = \zeta^{u^{-2}}t_u$. By \eqref{expansion}, each exponent $h$ in $Z_j$ at $c_u$ satisfies $h \equiv \delta_u + u^2\delta_j \pmod p$. Thus for $0 \le \nu \le 9$ a product $Z_{j_1}\cdots Z_{j_\nu}$ of weight $\omega = \sum_i \delta_{j_i} \bmod p$ involves only powers $t_u^e$ with
\begin{equation}
\label{positions}
 e \equiv \nu\delta_u + u^2\omega \pmod p, \qquad 0 \le e < \ell_u .
\end{equation}
For fixed $\nu$, each position $(u, e)$ determines a unique weight. Thus for $\nu = 9$, grouping rows and columns by weight puts $B$ in block diagonal form.

To form $J$, we choose a basis of the right kernel of each block of $B$ and reverse the coefficients at each cusp as in \eqref{pairing}. For a vector $v$ from the block of weight $\omega'$, the entry $v_{u,e}$ becomes the coefficient of $t_u^{\ell_u - 1 - e}$ in $H_u$. Since $t_u\,d/dt_u$ preserves exponents, multiplication by a term of degree $h$ in either $Z_j$ or $\partial Z_j$ gives an exponent
\[
 \ell_u - 1 - e + h \equiv u^2(\delta_j - \omega') - 1 \pmod p
\]
by \eqref{positions} with $\nu = 9$ and $\nu = 1$. Thus both halves of the corresponding row of $J$ in \eqref{rows} have weight $\delta_j - \omega'$. Distinct weights occupy disjoint columns, so the ranks of the blocks add.  We use congruences modulo $p$ only to group rows and columns. All matrix entries remain in $\mathbf Q$.

\subsection*{Computing the ranks}

The function \texttt{theta} truncates \eqref{expansion} modulo $t_u^{\ell_u}$. It suffices to take $|n| \le p$, since $|n| > p$ gives $|uj + 2pn| \ge 2p(p + 1) - (p - 2)^2 > p^2$. The function \texttt{positions} lists the pairs in \eqref{positions}, and \texttt{shifts} records the changes of position under multiplication by each term of $Z_j$.

Starting with $1 \in R$, the loop over degrees $\nu = 1, \ldots, 9$ (\texttt{m} in lines 71--91) multiplies a basis of the span of the degree-$(\nu - 1)$ products by each $Z_j$, retaining independent products in each weight. At degree nine we obtain a basis of the row space of the matrix $B$ in \eqref{monomials}.

When two rows have the same pivot column, \texttt{insert} multiplies each row by the leading entry of the other and subtracts to clear that column.  Dividing out common factors limits the growth of the entries. The function \texttt{kernel} sets each free coordinate in turn to one and the others to zero. It then solves by back substitution, rescaling the entire vector to clear denominators. Lines 93--98 check that each vector lies in the right kernel of its block of $B$ and that there are $b$ vectors in all.

Lines 100--116 construct the rows of $J$ in \eqref{rows} by reversing the coefficients at each cusp before multiplication. Here \texttt{a} is the weight $\omega'$ of the block of $B$ and \texttt{w} is the resulting weight $\delta_j - \omega'$. A term $\lambda t_u^h$ shifts the coefficients by $h$ places, multiplying them by $\lambda$ and $h\lambda$ in the two halves of the row. Since the pivot is always the first nonzero entry, the number of pivots in the first half gives the Petri rank. The total number gives the rank of $J$.

\clearpage

\subsection*{Integer elimination and the theta expansions}

\fvset{xleftmargin=17pt,fontsize=\footnotesize,numbers=left,numbersep=8pt,baselinestretch=0.90}
\begin{Verbatim}[firstnumber=1]
"""Exact ranks for X(p). Run with python3 -IB verify.py."""
from math import comb, gcd
from functools import cache
if not __debug__: raise RuntimeError('Run without -O')

def primitive(v):
    g = gcd(*v)
    return [x//g for x in v] if g > 1 else v

def insert(rows, v):
    # rows[i] starts at its pivot in column i.
    i = 0
    while True:
        h = next((a for a, x in enumerate(v) if x), None)
        if h is None:
            return False
        i += h
        v = primitive(v[h:])
        if i not in rows:
            rows[i] = v
            return True
        if abs(v[0]) < abs(rows[i][0]):
            rows[i], v = v, rows[i]
        u = rows[i]
        a, b = u[0], v[0]
        v = [a*x-b*y for x, y in zip(v[1:], u[1:])]
        i += 1

def kernel(rows, n):
    for f in range(n):
        if f in rows:
            continue
        v = [0]*n
        v[f] = 1
        for i in sorted(rows, reverse=True):
            u = rows[i]
            t = -sum(a*b for a, b in zip(u[1:], v[i+1:]))
            if t:
                g = gcd(t, u[0])
                v = [x*(u[0]//g) for x in v]
                v[i] = t//g
        yield primitive(v)

def delta(a):
    return (a*a-1)//8

def verify(p):
    k = (p-1)//2
    d, b = comb(k+1, 3), comb(k, 3)
    g = 1 + k*(k+1)*(2*k-5)//6
    I = range(1, p, 2)

    @cache
    def theta(u, j):
        return [(e, -1 if n%2 else 1) for n in range(-p, p+1)
                if (e := delta(u*j+2*p*n)) < u*u-1]

    @cache
    def positions(m, w):
        return [(u, e) for u in I[1:]
                for e in range((u*u*w+m*delta(u))%p, u*u-1, p)]

\end{Verbatim}

\clearpage

\subsection*{Multiplication and the two ranks}

\begin{Verbatim}[firstnumber=63]
    def shifts(src, dst, j, reverse=False):
        for i, (u, e) in enumerate(src):
            if reverse:
                e = u*u-2-e
            for h, c in theta(u, j):
                if e+h < u*u-1:
                    yield i, dst[u, e+h], c, h

    old = {0: [[int(e == 0) for u, e in positions(0, 0)]]}
    for m in range(1, 10):
        basis, blocks = {}, {}
        for w in range(p):
            dst = {z:i for i, z in enumerate(positions(m, w))}
            rows, basis[w] = {}, []
            for j in I:
                a = (w-delta(j))%p
                src = positions(m-1, a)
                terms = list(shifts(src, dst, j))
                for v in old.get(a, []):
                    y = [0]*len(dst)
                    for i, r, c, h in terms:
                        y[r] += c*v[i]
                    if insert(rows, y):
                        basis[w].append(y)
            blocks[w] = rows
        old = basis
        rank = sum(len(rows) for rows in blocks.values())
        print(p, 'degree', m, 'rank', rank, flush=True)
    assert rank == 8*d-b

    K = {}
    for w in range(p):
        K[w] = list(kernel(blocks[w], len(positions(9, w))))
        assert all(sum(x*y for x, y in zip(v, z)) == 0
                   for v in K[w] for z in basis[w])
    assert sum(map(len, K.values())) == b

    petri = joint = 0
    for w in range(p):
        out = [(u, e) for u in I[1:]
               for e in range((u*u*w-1)%p, u*u-1, p)]
        dst = {z:i for i, z in enumerate(out)}
        n, rows = len(out), {}
        for j in I:
            a = (delta(j)-w)%p
            terms = list(shifts(positions(9, a), dst, j, True))
            for v in K[a]:
                y = [0]*(2*n)
                for i, r, c, h in terms:
                    y[r] += c*v[i]
                    y[n+r] += h*c*v[i]
                insert(rows, y)
        petri += sum(i < n for i in rows)
        joint += len(rows)
    print(p, 'Petri', petri, 'joint', joint, flush=True)
    assert (petri, joint) == (g, 4*g-3)

for p in (29, 31, 37):
    verify(p)
print('PASS')
\end{Verbatim}

\clearpage


\end{document}